\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\input{glyphtounicode}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}
\newenvironment{proof}[1][Proof]{\par\smallskip\noindent\textit{#1.}\ }
  {\unskip\nobreak\hfill\(\square\)\par\smallskip}
\newcommand{\dd}{\,dx}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\title{A nested function-value sampling rule attaining\\sharp certificate cost and limiting density}
\author{Yin Haining}
\date{January 3, 2027\\Preprint R2}
\hypersetup{pdftitle={A nested function-value sampling rule attaining sharp certificate cost and limiting density},pdfauthor={Yin Haining}}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{integraldisplay}{222B FE02}
\pdfglyphtounicode{integraltext}{222B FE01}
\pdfglyphtounicode{parenleftBigg}{0028 FE04}
\pdfglyphtounicode{parenrightBigg}{0029 FE04}
\pdfglyphtounicode{bracketleftBigg}{005B FE04}
\pdfglyphtounicode{bracketrightBigg}{005D FE04}
\begin{document}
\maketitle
\begin{abstract}
For each fixed real $p\ge1$, we give a deterministic nested sampling
rule for an unknown bounded nondecreasing function. It splits an interval
of largest endpoint certificate at a depth-dependent proportion tending
to one half. At every individual query prefix, and under arbitrary ties,
the normalized certificate tends to the known optimal nested constant,
while the empirical distribution tends to the normalized
$p/(p+1)$ power of the derivative. The result allows jumps, singular
continuous parts, and zero-derivative regions. The proof uses a
nonstationary length overshoot law and an integrably dominated transfer
to function-value thresholds. The classical nested lower bound and its
constant are attributed to Ramshaw; the theorem here concerns their
attainment together with the sampling density by a function-value rule.
\end{abstract}

\section{Rule, statement, and the known benchmark}
Fix a real $p\ge1$ and a bounded nondecreasing function
$f:[0,1]\to\R$. For an interval $I=[a,b]$ let
\[
 H(I)=f(b)-f(a),\quad e(I)=|I|H(I)^p,
 \quad q=p+1,\quad\beta=\frac p{p+1},\quad h=\ln2.
\]
Start by querying $f(0),f(1)$. Select a current leaf maximizing $e(I)$.
If its depth in the binary tree is $d$, query
\begin{equation}\label{eq:rule}
 x=a+r_d(b-a),\qquad r_d=\frac12+\frac1{4\sqrt{d+1}}.
\end{equation}
Replace the leaf by its two children and repeat indefinitely. Every
query is new; previous queries are retained. The split proportions
do not depend on $p$, the derivative, or a tolerance. The priority
does depend on $p$, so the assertion below concerns a separate run
for each fixed $p$.

Write $\mathcal P_t$ for the partition with $t$ leaves,
$Q_t$ for its $t+1$ distinct endpoints, and
\[
 E_t=\sum_{I\in\mathcal P_t}e(I),\qquad
 \nu_t=\frac1{t+1}\sum_{x\in Q_t}\delta_x,
 \qquad g=f'\ \hbox{a.e.},\qquad S=\int_0^1g^\beta\dd.
\]
These are the Lebesgue endpoint certificates used in adaptive
monotone approximation~\cite{ggm}. The largest-box priority is
inherited from that setting; \eqref{eq:rule} changes the subdivision.

\begin{theorem}\label{thm:main}
For every fixed real $p\ge1$, every bounded nondecreasing $f$, and
every choice among maximal-cost ties, if $S>0$ then
\begin{equation}\label{eq:main}
 \frac{t^pE_t}{S^{p+1}}\longrightarrow
 C_p:=\frac{1-2^{-p}}{p(\ln2)^{p+1}},\qquad
 \nu_t\ \Rightarrow\ \frac{g^\beta}{S}\,dx.
\end{equation}
The limits hold at all integer times $t$, not just at completed
threshold partitions. If $S=0$, then $t^pE_t\to0$; no normalized
density conclusion is asserted.
\end{theorem}

Ramshaw's stickbreaking theorem~\cite[example (4), Theorem 5]{ramshaw}
already supplies the constant in \eqref{eq:main} as the optimal
limsup bound over all nested layouts. To see its application here,
for any nested partition define interval masses
\[
 m_I=S^{-1}\int_Ig^\beta\dd.
\]
Each new point splits one nonnegative mass into two, including
possible zero masses, precisely as allowed by stickbreaking.
Intervalwise H\"older gives
\[
 E_t\ge S^{p+1}\sum_{I\in\mathcal P_t}m_I^{p+1}.
\]
Ramshaw's result for the exponent $p+1>1$ implies
\[
 \limsup_{t\to\infty}\frac{t^pE_t}{S^{p+1}}\ge C_p.
\]
This lower bound, the constant, and the extension by this mass
transformation are not new claims here. The point of
Theorem~\ref{thm:main} is simultaneous attainment and distributional
convergence by the stated value-query rule, without knowing $g$ or
$S$. The paper does not claim a new general stickbreaking inequality.

\section{A length overshoot law}
First ignore $f$ and consider the fixed subdivision tree defined by
\eqref{eq:rule}. A uniformly chosen point determines a random path.
At step $j\ge1$ the length multiplier is $r_{j-1}$ or $1-r_{j-1}$,
with those respective probabilities. The choices at different steps
are independent, since conditional on each interval the point is
uniform there. Let $X_j$ be minus the logarithm of this multiplier
and put $Z_n=\sum_{j=1}^nX_j$. There is an absolute constant $c$ such that
\begin{equation}\label{eq:increments}
 |X_j-h|\le c j^{-1/2},\quad
 \E X_j=h+O(j^{-1}),\quad
 \operatorname{Var}(X_j)=O(j^{-1}).
\end{equation}
The mean is the binary entropy, hence is at most $h$. These estimates
follow by expanding $\log(1\pm1/(2\sqrt j))$; enlarging $c$ covers
the first finitely many terms. In particular
\[
 \E(Z_n-nh)=O(\log(n+1)),\qquad
 \operatorname{Var}(Z_n)=O(\log(n+1)).
\]

\begin{lemma}\label{lem:overshoot}
Let $L\to\infty$, $T_L=\min\{j:Z_j\ge L\}$ and
$Y_L=Z_{T_L}-L$. Then $Y_L$ converges in distribution to the uniform
law on $[0,h]$. The assertion remains true conditional on any fixed
finite path prefix, and with a strict crossing in place of $\ge$.
Moreover,
\begin{equation}\label{eq:moments}
 \E e^{Y_L}\to\frac1h,\qquad
 \E e^{-pY_L}\to\frac{1-2^{-p}}{ph}.
\end{equation}
\end{lemma}
\begin{proof}
For a fixed nonzero integer $k$ put $\omega=2\pi k/h$. Directly,
\begin{align*}
 |\E e^{i\omega X_j}|^2
 &=1-2r_{j-1}(1-r_{j-1})\left[1-\cos\left(
 \omega\log\frac{1-r_{j-1}}{r_{j-1}}\right)\right].
\end{align*}
The log ratio equals $-j^{-1/2}+O(j^{-3/2})$. Thus, for all
sufficiently large $j$, the last expression is at most
$1-c_k/j$ for some $c_k>0$. The product of these Fourier factors
tends to zero. It follows that $Z_n-L$ modulo $h$ converges to the
uniform circular law for any deterministic choices of $L$; changing
$L$ changes only the phases, not these bounds. Conditioning on a
fixed finite prefix removes finitely many factors and adds a
deterministic shift, so the same statement holds conditionally.

Let $n=\lfloor L/h\rfloor$ and
$w=\lceil\log^2(n+2)\rceil$. Chebyshev's inequality and
\eqref{eq:increments} show that
\[
 \Prob\{Z_{n-w}<L\le Z_{n+w}\}\longrightarrow1.
\]
For example the mean gap on each side is
$hw+O(\log n)$, whereas the standard deviation is
$O(\sqrt{\log n})$. On this event, $|T_L-n|\le w$, and
\[
 |Z_{T_L}-Z_n-h(T_L-n)|\le\frac{2cw}{\sqrt{n-w}}\longrightarrow0.
\]
Thus $Y_L$ modulo $h$ has the uniform circular limit. Globally,
$0\le Y_L\le\ln4$, because every multiplier is at least $1/4$.
On the displayed event $Y_L\le X_{T_L}=h+o(1)$. Any real weak limit
is therefore supported on $[0,h]$ and has uniform circular
pushforward. The circular limit has no atom at $0$, ruling out
atoms at either endpoint of $[0,h]$; the real limit is exactly
uniform on this interval. This support argument is needed to pass
from the circle to the real line. The strict crossing has the same
window and support estimates. Fixed-prefix conditioning changes only
finitely many summands and leaves the proof unchanged. Finally the
uniform bound $Y_L\le\ln4$ permits passage to both exponential
moments, whose integrals on $[0,h]$ give \eqref{eq:moments}.
\end{proof}

For fixed $u>0$ let $l_{\theta/u}(x)$ be the leaf length at $x$ in
the partition stopped the first time length is at most $\theta/u$.
Put
\[
 W_\theta^u(x)=\frac\theta{l_{\theta/u}(x)},\qquad
 V_\theta^u(x)=\left(\frac{l_{\theta/u}(x)}\theta\right)^p.
\]
Lemma~\ref{lem:overshoot} and its conditional version give
\begin{equation}\label{eq:weakstar}
 W_\theta^u\stackrel{*}{\rightharpoonup}\frac u h,
 \qquad V_\theta^u\stackrel{*}{\rightharpoonup}
             u^{-p}\frac{1-2^{-p}}{ph}
 \quad\hbox{in }L^\infty(0,1),\qquad\theta\downarrow0.
\end{equation}
Indeed, $l_{\theta/u}=(\theta/u)e^{-Y}$ along a random path.
Conditional moments give convergence on each fixed tree interval.
The maximum depth-$d$ diameter is at most $(3/4)^d$, so simple
functions on those intervals are dense in $L^1$. For small $\theta$,
$u\le W_\theta^u\le4u$ and
$(4u)^{-p}\le V_\theta^u\le u^{-p}$. These bounds extend convergence
from interval indicators to all $L^1$ test functions, proving
\eqref{eq:weakstar}.

\section{Transfer to the unknown monotone function}
\subsection{Area threshold partitions and domination}
Let $V=f(1)-f(0)$. If $V=0$, all costs vanish and
Theorem~\ref{thm:main} holds in its $S=0$ form. Suppose $V>0$.
A depth-$d$ node satisfies $e(I)\le V^p(3/4)^d$; hence above any
positive threshold there are only finitely many nodes. For $s>0$
let $\mathcal P_s$ be the finite tree cut stopped when $e(I)\le s$
is first reached on each path. Write $t_s$ for its number of leaves,
$l_s(x)$ for the leaf length and $g_I=H(I)/|I|$. Put
\[
 \theta=s^{1/q},\qquad W_s=\frac\theta{l_s},\qquad
 U_s=g_I^p\left(\frac{l_s}\theta\right)^p.
\]
Let $\mathcal M(x)=\sup_{J\ni x}g_J$ over tree ancestors. As with
any interval subdivision tree, first-crossing nodes for $g_J>A$
have disjoint interiors and increments of total at most $V$. Thus
\begin{equation}\label{eq:maximal}
 |\{\mathcal M>A\}|\le\min(1,V/A),\qquad
                 \mathcal M^\beta\in L^1(0,1).
\end{equation}
For $s<V^p$ the root has split. The parent of a stopped leaf has
cost greater than $s$, and its child length is at least one quarter
of the parent length. Consequently
\begin{equation}\label{eq:domination}
 W_s\le4\mathcal M^\beta,\qquad 0\le U_s\le W_s.
\end{equation}
The second inequality is just $e(I)\le\theta^q$.

Outside the countable endpoints, at almost every $x$, averages over
shrinking tree intervals tend to $g(x)$ by differentiability of a
monotone function. If $g(x)=0$, the threshold depth either tends to
infinity, with parent average tending to zero, or is eventually
fixed. In the first case the parent bound giving
\eqref{eq:domination} tends to zero; in the second
$\theta/l_s\to0$ directly. Thus $W_s,U_s\to0$ almost everywhere on
$\{g=0\}$, and domination controls its integrals. This includes the
contribution of jumps and singular continuous parts; it does not
replace their endpoint increments by derivative integrals.

\subsection{Positive derivative bands}
We claim that for every bounded measurable test function $\psi$,
\begin{equation}\label{eq:weighted}
 \int\psi W_s\dd\longrightarrow\frac1h\int\psi g^\beta\dd,
 \qquad
 \int\psi U_s\dd\longrightarrow
              \frac{1-2^{-p}}{ph}\int\psi g^\beta\dd.
\end{equation}
Here are the details of the passage from length to area thresholds.
It suffices to use nonnegative $\psi$ and then take differences.
On $\{g>0\}$ use the finite dominating measure
$\mathcal M^\beta dx$. First restrict to $a\le g\le A$; sending
$a\downarrow0,A\uparrow\infty$ loses arbitrarily little of this
measure on $\{g>0\}$. Egorov's theorem then removes a set of
arbitrarily small dominating measure so that the deep interval
averages approximate $g$ uniformly in relative error. Cut the
remaining range of $g$ into finitely many narrow multiplicative
bands, allowing for that approximation error. On each resulting
good measurable set there are fixed $g_-,g_+>0$ with ratio arbitrarily
close to one, such that for every sufficiently deep node on its
paths,
\[
 g_-\le g(x),g_I\le g_+.
\]
The finitely many shallower nodes meeting such a set all have
positive cost: they contain an interior point of positive derivative.
Taking $s$ small enough therefore passes all these shallow nodes;
the corresponding length thresholds do so as well.

Put $u_-=g_-^\beta$, $u_+=g_+^\beta$. Since
$e(I)=|I|^qg_I^p$, stopping at length $\theta/u_-$ occurs no later
along a path than the area stopping, which occurs no later than
stopping at length $\theta/u_+$. Thus on the good set
\begin{equation}\label{eq:sandwich}
 W_\theta^{u_-}\le W_s\le W_\theta^{u_+},\qquad
 g_-^pV_\theta^{u_+}\le U_s\le g_+^pV_\theta^{u_-}.
\end{equation}
Apply \eqref{eq:weakstar} with the fixed band's indicator times
$\psi$. The lower and upper constants in the second inequality are
$g_-^pg_+^{-p\beta}(1-2^{-p})/(ph)$ and
$g_+^pg_-^{-p\beta}(1-2^{-p})/(ph)$; as the relative band width
tends to zero both approach $g^\beta(1-2^{-p})/(ph)$.
The first inequality similarly tends to $g^\beta/h$. The exceptional
sets cost arbitrarily little by \eqref{eq:domination}. Finally use
the already proved zero-derivative convergence. This proves
\eqref{eq:weighted} without a positive global derivative bound.

Since $\int W_s\dd=\theta t_s$ and
$\int U_s\dd=\theta^{-p}E(\mathcal P_s)$, define
$A=S/h$, $B=S(1-2^{-p})/(ph)$ to obtain
\begin{equation}\label{eq:threshold}
 \theta t_s\to A,\qquad
 \theta^{-p}E(\mathcal P_s)\to B.
\end{equation}
When $S>0$, the normalized leaf-count density $1/(t_sl_s)$
converges against continuous tests to $g^\beta/S$ by
\eqref{eq:weighted}. Replace each leaf's uniform unit mass by
a unit mass at its left endpoint. For continuous $\psi$ the
normalized error is at most
\[
 \omega_\psi(\delta)+\frac{2\|\psi\|_\infty}{t_s\delta},
\]
because at most $1/\delta$ disjoint leaves have length greater than
$\delta$. First let $s\downarrow0$, then $\delta\downarrow0$.
Including the right endpoint $1$ changes the normalized measure by
$O(1/t_s)$. The threshold query points consequently have the same
weak limit.

\section{All query times and arbitrary partial ties}
For a split whose nonnegative increments are $a,b$, the two child
lengths are at most $3/4$ of the parent. Hence
\begin{equation}\label{eq:contraction}
 e(I_L)+e(I_R)\le\tfrac34|I|(a^p+b^p)
                      \le\tfrac34e(I).
\end{equation}
In particular each child costs less than its positive-cost parent,
total cost decreases under refinement, and greedy selected costs
are nonincreasing. Put $M_t=\max_{I\in\mathcal P_t}e(I)$.
For $V>0$ this is positive at every finite time, because the
endpoint increments telescope to $V$ and all leaf lengths are
positive. Also $M_t\to0$: otherwise the algorithm would endlessly
split different nodes in a finite set above a positive threshold.

Write $s=M_t$ and let $0<\gamma<1$ be fixed. Every node with cost
greater than $s$ has been split, and every node already split had
cost at least $s>\gamma s$. Consequently
\begin{equation}\label{eq:refinement}
 \mathcal P_s\preceq\mathcal P_t\preceq\mathcal P_{\gamma s},
\end{equation}
where $\preceq$ denotes refinement from coarse to fine. Equality
at cost $s$ allows any partially processed set of tied leaves.
With $\theta=s^{1/q}$, monotonicity of count and cost and
\eqref{eq:threshold} give, first letting $t\to\infty$ with
$\gamma$ fixed,
\begin{align}
 A&\le\liminf\theta t\le\limsup\theta t
                       \le A\gamma^{-1/q},\label{eq:countbounds}\\
 B\gamma^{p/q}&\le\liminf\theta^{-p}E_t
       \le\limsup\theta^{-p}E_t\le B.\label{eq:costbounds}
\end{align}
Only now let $\gamma\uparrow1$. It follows that
$\theta t\to A$ and $\theta^{-p}E_t\to B$. Thus for $S>0$
\[
 \frac{t^pE_t}{S^q}\longrightarrow\frac{A^pB}{S^q}
                   =\frac{1-2^{-p}}{ph^{p+1}}.
\]
If $S=0$, the same inequalities give both normalized quantities
tending to zero, so their product $t^pE_t$ tends to zero as well.
The constant-function case was treated separately.

For the empirical measures suppose $S>0$. The count comparison
gives for each fixed $\gamma$
\begin{equation}\label{eq:doublelimit}
 0\le\limsup_{t\to\infty}\frac{t-t_s}{t_s}
          \le\gamma^{-1/q}-1,
             \qquad s=M_t.
\end{equation}
Letting $\gamma\uparrow1$ proves $(t-t_s)/t_s\to0$.
In particular, a fixed $\gamma$ does not itself make the difference
between the two threshold counts $o(t)$; the order of these limits
is essential. The query set of $\mathcal P_s$ is contained in $Q_t$,
and exactly $t-t_s$ points have been added. Their normalized
empirical measures differ on a bounded test function by at most
$2\|\psi\|_\infty(t-t_s)/(t+1)$, which tends to zero.
The threshold weak limit already proved therefore transfers to
every individual greedy prefix. This proves Theorem~\ref{thm:main}.

\begin{remark}
No assertion is made that the same ordering of queries works
simultaneously for different $p$. Nor is a normalized density
claimed on purely singular inputs. The largest-certificate
selection and the nonstationary split rule together are needed in
the proof: the former allows \eqref{eq:refinement}, while the latter
provides the length moments and the spatial weak-* limit.
\end{remark}

\end{document}